\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs,tabularx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathcal E}
\newcommand{\Hplus}{\mathcal H^+}
\newcommand{\Rad}{\lvert x_{\mathrm{sp}}\rvert}
\newcommand{\repo}{https://github.com/tomato414941/truth-mines}
\newcommand{\proofcommit}{7a0dd7195fb65ad56cbcaa224da4611c56685ce4}
\newcommand{\vblsrc}{\repo/blob/\proofcommit/TruthMines/Results/VacuumBlackLensNonexistence}

\title{Exterior axis corners and horizon topology\texorpdfstring{\\}{ }of smooth five-dimensional vacuum black holes}
\author{}
\date{31 December 2026}
\hypersetup{pdftitle={Exterior axis corners and horizon topology of smooth five-dimensional vacuum black holes}}

\begin{document}
\maketitle

\begin{abstract}
Consider a smooth, asymptotically flat, stationary and biaxisymmetric
five-dimensional Ricci-flat spacetime with a single connected future
Killing horizon. We assume a globally hyperbolic and simply connected
domain of outer communications, the regular-orbit Killing-Gram signature,
and an invariant transverse spacelike section with compact core, smooth
horizon collar and finitely many torus fixed points. For either positive
or zero surface gravity, the horizon section is homeomorphic to $S^3$
or $S^1\times S^2$, and the spacelike slice has zero ordinary exterior
axis corners in the first case and exactly one in the second. In
particular a nontrivial lens-space
horizon is excluded. The proof passes from intrinsic Lorentzian data to
a Weyl boundary problem and identifies its ordinary axis sites bijectively
with the actual slice fixed points. Lean~4 checks the theorem, including
spherical examples in both surface-gravity regimes.
\end{abstract}

\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small\textbf{Research and verification disclosure.}
The project operator directed the research and specified the scope of the
strengthened theorem. AI systems developed the formal proof, drafted the
exposition, and carried out literature and consistency checks. The theorem
and its witnesses were checked by the Lean~4 kernel. Technical verification
documented here consists of the kernel check and independent AI review.
No human verification of the proof is claimed here.
\end{minipage}}

\section{Introduction}

A stationary five-dimensional vacuum black hole with two axial rotations
has a two-dimensional orbit space. The lattice directions of the circles
that collapse at its axis intervals encode the topology of a horizon
section. In the setting of Hollands and Yazadjiev~\cite{HY}, the possibilities
include a sphere, a ring and a lens space. Smoothness of the axis corners
constrains adjacent lattice vectors. It does not, by itself, preclude
lens-space directions on opposite sides of a horizon.

The balance conditions for a vacuum lens are an additional obstruction.
Lucietti and Tomlinson~\cite{LTintegrability,LTlens} derived boundary data
from the vacuum equations and studied the simplest $L(n,1)$ diagram with
one finite axis. Their analytic exclusion in two singly spinning sectors
was accompanied by numerical evidence for generic two-spin data. Exact
infeasibility for the corresponding necessary algebraic system was later
reported in~\cite{IRSI}. The existence construction of Khuri, Weinstein and
Yamada~\cite{KWY} for singular harmonic-map data does not supply the axis
balance required here. Armas~\cite[Supplement \S S7.1]{Armas} discusses
conditional vacuum obstructions in a study of regular lenses in minimal
supergravity.

The result below concerns the actual fixed points on a spacelike section
of the exterior. An antecedent Weyl theorem in the same Lean library
classifies complete finite rod lists under chart and boundary assumptions. We derive
the chart conditions from the spacetime hypotheses and keep the
correspondence between the ordinary sites of those lists and the slice
fixed points. This yields the corner count in the ring branch as well as
the lens-space exclusion. Section~\ref{sec:wen} compares the result with
Wen's determinant obstruction~\cite{Wen}.

\section{Geometric setting and theorem}

Write $T$ for the stationary generator and $\Phi_1,\Phi_2$ for the two
axial generators, with standard periods $2\pi$. The axial lattice is
$\Z^2$ in this basis. At a point of an ordinary open axis one primitive
circle collapses. An ordinary axis corner is a point of the section at
which both axial vector fields vanish. Horizon--axis endpoints have a
separate role in the Weyl diagram.

\begin{definition}[Exterior class]\label{def:class}
The following conditions specify the class used in the theorem.
\begin{enumerate}
\item $(M,g)$ is a smooth, Hausdorff, second-countable, time-oriented
      five-dimensional Lorentzian manifold with $\operatorname{Ric}(g)=0$.
      Smooth commuting isometric flows of $\R$ and $\T^2$ have generators
      $T$ and $(\Phi_1,\Phi_2)$, respectively.
\item A smooth end chart carries the region
      $\{(x^0,x_{\mathrm{sp}})\in\R\times\R^4\mid\Rad>R_0\}$, $R_0>0$,
      diffeomorphically onto an open end $M_{\mathrm{end}}$. It intertwines
      the flows with time translations and the standard rotations of the
      two Cartesian coordinate planes. For some $\alpha\ge2$, each
      metric component differs from its Minkowski value by
      $O(\Rad^{-\alpha})$, with $k$th Cartesian derivative
      $O(\Rad^{-\alpha-k})$ for every $k\ge0$. The stationary generator
      is future timelike on this end.
\item The domain of outer communications
      $\E=I^{-}(M_{\mathrm{end}})\cap I^{+}(M_{\mathrm{end}})$
      is strongly causal, has compact internal causal diamonds and is
      simply connected. At each point of $\E$ where $\Phi_1,\Phi_2$ are
      linearly independent, their Gram block is positive definite and
      the Gram determinant of $(T,\Phi_1,\Phi_2)$ is negative.
\item A closed connected torus-invariant acausal section $\Sigma$
      lies in $\E\cup\Hplus$, where
      $\Hplus=\partial\E\cap I^{+}(M_{\mathrm{end}})$. Its core
      $\Sigma\setminus M_{\mathrm{end}}$ is compact. In the end chart
      it agrees with $x^0=0$. It meets every stationary orbit in $\E$
      at a unique flow parameter. Its interior $\Sigma\cap\E$ is marked
      by a smooth embedded spacelike four-manifold everywhere transverse
      to $T$. The set
      \[
        C(\Sigma)=\{x\in\Sigma\mid\Phi_1(x)=0,\ \Phi_2(x)=0\}
      \]
      is finite.
\item There is a compact connected smooth three-manifold $H$ embedded
      as $\Sigma\cap\partial\E$. Stationary flow from this embedding
      parametrizes $\Hplus$ as a smooth embedded Killing horizon on
      $\R\times H$. Its future null generator is
      $K=T+\Omega_1\Phi_1+\Omega_2\Phi_2$ for constant $\Omega_1,\Omega_2$.
      On $\Hplus$ it satisfies
      $d\bigl(g(K,K)\bigr)=-2\kappa\,g(K,\cdot)$ for constant
      $\kappa\ge0$. The embedding of $H$ extends at radial coordinate
      zero to a smooth equivariant spacelike collar on $\R\times H$.
      A collar point lies in $\Sigma$ exactly when its radial parameter
      is nonnegative. The positive side lies in $\E$, and the collar
      covers a relative neighborhood of $H$ in $\Sigma$. The radial
      tangent at the cut is transverse to $\Hplus$.
\end{enumerate}
\end{definition}

The simple connectivity, Gram signature, slice and collar requirements
are input. They make explicit the geometric scope of the statement in
the setting of~\cite{HY,Chrusciel,FL}. In particular, the area-function
and timelike-span results of Chru\'{s}ciel~\cite[Theorems~5.1 and 6.1]{Chrusciel}
give context for the stated regular-orbit Gram hypothesis. The spacetime-to-Weyl reduction,
the absence of exceptional regular orbits, and the rod and corner
conditions needed below are derived within this class.

\begin{theorem}[Horizon and corner rigidity]\label{thm:main}
For any exterior in Definition~\ref{def:class}, the pair
$(H,\lvert C(\Sigma)\rvert)$ belongs to the following list, with $H$
understood up to homeomorphism:
\[
  (S^3,0),\qquad (S^1\times S^2,1).
\]
Thus $H$ is not homeomorphic to any $L(p,q)$ with $p\ge2$ and
$\gcd(p,q)=1$. The conclusion applies both when $\kappa>0$ and when
$\kappa=0$. The class contains a spherical example in each regime.
\end{theorem}

The count is made on the actual marked slice, including any point of
$C(\Sigma)$ that could a priori lie on its horizon cut. The proof puts
every such point in $\E$. Consequently the count excludes configurations
with two or more ordinary exterior axis corners. It classifies the
corner count and horizon topology of the specified exteriors.
Finiteness of $C(\Sigma)$ is an input in Definition~\ref{def:class}.
The two formalized existence witnesses have spherical horizons. The
ring conclusion is universal over any exterior in the class with a
ring horizon.

\section{From the intrinsic geometry to rod data}\label{sec:reduction}

We use the Weyl orbit coordinate convention $(\rho,z)$, with $\rho>0$
in the regular orbit interior and with common horizon endpoints $0$ and
$h\ge0$ on $\rho=0$. In the degenerate case both endpoints refer to the
same height, while the two incident axis chains still have distinct
labels. Here are the reduction ingredients used by the proof.

\paragraph{Orbit space and lattice data.}
Vacuum circularity yields orthogonal local orbit charts for the commuting
Killing fields. The free regular quotient is a smooth simply connected
surface. The boundary charts give the finite chains of primitive circle
stabilizers, with determinant of absolute value one at a smooth ordinary
axis corner. This construction covers all points of $C(\Sigma)$ by
axis--axis corner charts inside $\E$. A separate horizon construction
identifies $H$ equivariantly with the quotient of $[0,1]\times\T^2$
that collapses the left and right horizon-adjacent circle subgroups at
the respective endpoints.
In the degenerate case it also constructs a smooth Gaussian-null collar.

\paragraph{Global Weyl coordinates.}
The area function in the regular quotient solves the harmonic equation
obtained from the vacuum system. Its harmonic conjugate defines the
second Weyl coordinate. The properness and noncriticality estimates
give a global Weyl diffeomorphism; the boundary construction extends
the orbit map to $\E$ with the full stationary--axial orbits as fibers.
The normalized boundary pattern uses a chain on each side of $[0,h]$.
Each chain has a site of parameter $h$ for its horizon-adjacent axis.
Its other sites have parameters $i>h$ and have common heights $h-i$
on the left and $i$ on the right. These other sites come from the
actual ordinary corner images on the respective sides. Conversely,
every ordinary corner image lies outside the closed horizon height
interval and belongs to the appropriate site set. The reflected
normalization exchanges the two sides and preserves these correspondences.
If ordinary corners are present, the canonical orientation places an
occupied side on the left. It compares the outermost-corner lapse values
when both sides are occupied.

\paragraph{Boundary conditions and surface gravity.}
Cartesian falloff supplies the sector limits and normalization at
infinity. The corner charts supply the smooth period and Gram-slope
conditions, with zero conical defect. At positive surface gravity the
horizon is represented by a positive-length segment with the required
current bounds. At zero surface gravity the Gaussian-null collar is
transferred to blown-up Weyl conjugate coordinates. It gives the
uniform polar estimate up to the two pole directions, the one-sided
Gram puncture limits and the near-puncture lapse bound. These conditions
place the constructed chart in the segment or puncture case of the
same Weyl boundary problem. They are the interface to the antecedent
machine-checked classification, rather than additional hypotheses on
the spacetime theorem.

\section{Counting corners and identifying the horizon}\label{sec:count}

\begin{proposition}[Ordinary sites count actual points]\label{prop:sites}
Let $A_-$ and $A_+$ denote the finite site sets on the normalized left
and right axis chains, using the outward parameter in each chain. Then
\[
  \lvert C(\Sigma)\rvert
   = \bigl\lvert A_-\setminus\{h\}\bigr\rvert
    +\bigl\lvert A_+\setminus\{h\}\bigr\rvert.
\]
\end{proposition}

\begin{proof}
The boundary correspondence in Section~\ref{sec:reduction} realizes
each of these ordinary sites by a point of $C(\Sigma)$ and sends every
point of $C(\Sigma)$ to such a site. Heights are injective within each
chain. Ordinary heights of the left chain are negative, while those
of the right chain are greater than $h\ge0$. The two image sets are
therefore disjoint, even at $h=0$.

Two slice fixed points of the same height have the same extended Weyl
coordinates. Since the fibers are full stationary--axial orbits,
one point can be reached from the other by an axial action followed
by a stationary translation. Both axial generators vanish at the
starting point, so it is fixed by both one-parameter axial groups and
by their product. The stationary action meets the slice at a unique
parameter, hence its translation is zero. The two points coincide.
Thus the correspondence is a bijection with the disjoint union of
the ordinary site sets. The initial site is erased separately on each
side, even when the horizon has a single puncture height.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the canonical orientation, the full-diagram Weyl theorem gives the
possibilities in Table~\ref{tab:diagrams}. The lists in the table have
one generator per site, including the horizon-adjacent site on each
side. A determinant in the table means the absolute lattice determinant
of the generators immediately incident to the horizon.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llllc@{}}
\toprule
Left list & Right list & Determinant & Horizon & Ordinary corners\\
\midrule
$[(0,1)]$ & $[(1,0)]$ & $1$ & $S^3$ & $0$\\
$[(0,1),(1,0)]$ & $[(1,0)]$ & $0$ & $S^1\times S^2$ & $1$\\
\bottomrule
\end{tabular}
\caption{The two possible normalized complete diagrams and their
intrinsic corner counts. The left list runs from infinity toward the
horizon, whereas the right list runs from the horizon toward infinity.}
\label{tab:diagrams}
\end{table}

Proposition~\ref{prop:sites} identifies the two counts as
$(1-1)+(1-1)=0$ and $(2-1)+(1-1)=1$. If the determinant is one,
the two primitive collapsing vectors form an integral basis, so the
horizon gluing collapses the two coordinate circles at opposite ends.
In angles adapted to this ordered basis, the first circle collapses
at $t=0$ and the second at $t=1$. The resulting space is $S^3$, with the
parametrization $(\sin(\pi t/2)e^{i\phi_1},\cos(\pi t/2)e^{i\phi_2})$
with $0\le t\le1$. If the determinant is zero, primitivity implies
that the two generators define the same circle subgroup. The other
circle survives, and the collapsed circle suspends to $S^2$. The
product is therefore $S^1\times S^2$.

The standard lens space $L(p,q)$ is the quotient of $S^3\subset\mathbb C^2$
by the cyclic action of weights $(1,q)$ and order $p$. For the indicated
coprime parameters it has fundamental group $\Z/p\Z$. This is distinct
from the trivial group of $S^3$ and the infinite cyclic group of
$S^1\times S^2$. The spherical examples come from the static
Schwarzschild--Tangherlini spacetime~\cite{Tangherlini} and the extremal
equal-spin Myers--Perry spacetime~\cite{MP}, with normalized surface
gravities $1$ and $0$, respectively. The examples meet the same
intrinsic hypotheses as the classification.
\end{proof}

\section{Comparison with the determinant obstruction}\label{sec:wen}

Wen's full manuscript, including Supplement \S\S S1--S7, gives a
determinant dichotomy for smooth vacuum single-horizon exteriors in
both surface-gravity regimes~\cite[Theorem~1 and Supplement \S S5]{Wen}.
Writing $d_0$ for the ordinary corner count and $p$ for the absolute
determinant across the horizon, its conclusion is $p=1$ when $d_0=0$
and $p=0$ when $d_0\ge1$. This overlaps the lens exclusion at the
level of the determinant and the induced horizon topology. The
determinant-zero branch of that result leaves positive corner counts
undistinguished. Our use of the full lists gives $d_0=1$ in the
ring branch, including $\kappa=0$. For example, put $e_2=(0,1)$ at the
left end and $e_1=(1,0)$ at the right end. The schematic list
\[
  e_2,\ (1,1),\ H,\ (1,1),\ e_1
\]
has unimodular adjacent ordinary axis pairs and horizon determinant
zero. It has two ordinary corners, so it cannot be the diagram of an
exterior in our class. The list illustrates the difference between
the two conclusions at the level of lattice data. For positive Weyl
length, Wen's Supplement \S S6.2 bounds the normalized horizon size by
$\eta<1/6$ whenever a prefix or suffix minor satisfies $\lvert P_J\rvert\ge1$.
These one-sided bounds alone allow small $\eta$ and do not exclude a
nonzero minor in the determinant-zero branch. That estimate uses the
positive-length horizon data.

The geometric assumptions differ in both directions. Wen uses the
differentiated stationary asymptotic expansion of Lucietti--Tomlinson
\cite[Eqs.~(194)--(199)]{LTintegrability}. Proposition~2 and Supplement
\S S1 derive simple connectedness, timelikeness of the stationary field
projected orthogonally to the circles, Killing horizon structure, and
the global Weyl chart in the stated setting. Wen's (H3) assumes the
horizon torus quotient is a closed interval with primitive collapsing
circles at its poles. Condition (H4) assumes a compact orbit-surface
core after capping by the horizon collar and truncating the flat end,
using a topological attachment before collapse to a puncture at
extremality. Condition (H5) assumes a finite diagram of elementary-flat
axes with period $2\pi$, smooth unimodular ordinary corners and no
exceptional orbits. Supplement \S S2.4 uses the near-horizon coordinates
of Figueras--Lucietti~\cite[Eqs.~(14)--(21)]{FL} to prove uniform
transport through both poles. Supplement \S S5.2 recovers the topological
conclusion from the rod pair.

In Definition~\ref{def:class} the simple connectivity and the regular-orbit
Killing-Gram signature are given, along with the partial Cauchy slice and
smooth equivariant collar. The Cartesian falloff yields the Weyl sector
limits used by the formal proof. The formal reduction supplies the regular
stabilizer result, the primitive rod chains, corner unimodularity,
equivariant horizon gluing and the degenerate boundary estimates.
The comparison is between the hypotheses and conclusions of the two
results. Wen supplies a paper proof, and no Lean verification of that
proof was identified. The analytic, nondegenerate study of Brofos
\cite{Brofos} already gives a Lean classification allowing only a
three-rod sphere or a four-rod ring from its analytic boundary data.
It provides a written spacetime-to-boundary reduction and an exterior
isometry conclusion under its comparison hypotheses. Our contribution
uses the antecedent complete Weyl diagrams to prove smooth intrinsic
rigidity in both regimes within the kernel, including the exact
ordinary corner count for a degenerate ring horizon.

\section{Formalization and verification}\label{sec:formal}

The complete theorem is proved in Lean~4 at the public verification
revision \href{https://github.com/autonomy414941/truth-mines/commit/\proofcommit}{\texttt{7a0dd7195fb6}}
of Truth Mines, associated with \href{\repo/pull/2104}{pull request \#2104}.
\href{\vblsrc/Statement/Spacetime.lean}{The geometric structure} gives
the exact conditions of Definition~\ref{def:class}, and
\href{\vblsrc/Statement.lean}{the closed claim} pairs the horizon
classification with both examples. The\,
\href{\vblsrc/Solution.lean}{public solution} has this claim as its
exact type. An audit of all 79 package modules accepted the compiled
artifacts and reports only \texttt{propext}, \texttt{Classical.choice},
and \texttt{Quot.sound} for the exported theorem. The result relies on
Lean's kernel and the imported mathematical library.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}p{0.32\linewidth}X@{}}
\toprule
Mathematical step & Declaration and source module\\
\midrule
Intrinsic orbit geometry &
\href{\vblsrc/Reduction/OrbitManifold.lean}{\texttt{orbitManifoldData\_exists}}\\
Global Weyl map and exhaustive corner coverage &
\href{\vblsrc/Reduction/GlobalWeylMap.lean}{\texttt{globalWeylMapData\_exists}}\\
Infinity, corners and horizon segment &
\href{\vblsrc/Reduction/InfinityAndCorners.lean}{\texttt{infinityAndCornersData\_exists}}\\
Uniform degenerate boundary estimates &
\href{\vblsrc/Reduction/DegenerateHorizonBridge.lean}{\texttt{degenerateHorizonData\_exists}}\\
Slice-to-site bijection and assembly &
\href{\vblsrc/Reduction/Assembly.lean}{\texttt{axisCorners\_card}}, using the coverage in the global Weyl construction\\
Antecedent Weyl diagram theorem &
\href{\repo/blob/\proofcommit/TruthMines/Results/WeylBlackLens/Solution.lean}{\texttt{WeylBlackLens.vacuumLens}}\\
Full diagrams, horizon gluing and lens-space exclusion &
\href{\vblsrc/LensTopology.lean}{\texttt{weylLensExclusion\_proof}}\\
Metric examples in both regimes &
\href{\vblsrc/Witnesses.lean}{\texttt{mpWitness}} at $0$ and $1$\\
\bottomrule
\end{tabularx}
\caption{Selected points of entry into the frozen kernel proof. The
mathematical argument in Sections~\ref{sec:reduction}--\ref{sec:count}
explains the composition of these checked results.}
\end{table}

\bibliographystyle{alpha}
\bibliography{references}

@article{HY,
  author = {Hollands, Stefan and Yazadjiev, Stoytcho},
  title = {Uniqueness theorem for 5-dimensional black holes with two axial {Killing} fields},
  journal = {Communications in Mathematical Physics},
  volume = {283},
  pages = {749--768},
  year = {2008},
  note = {\href{https://arxiv.org/abs/0707.2775v2}{arXiv:0707.2775v2}}
}

@article{Chrusciel,
  author = {Chru{\'s}ciel, Piotr T.},
  title = {On higher dimensional black holes with abelian isometry group},
  journal = {Journal of Mathematical Physics},
  volume = {50},
  pages = {052501},
  year = {2009},
  note = {\href{https://arxiv.org/abs/0812.3424v1}{arXiv:0812.3424v1}}
}

@article{FL,
  author = {Figueras, Pau and Lucietti, James},
  title = {On the uniqueness of extremal vacuum black holes},
  journal = {Classical and Quantum Gravity},
  volume = {27},
  pages = {095001},
  year = {2010},
  note = {\href{https://arxiv.org/abs/0906.5565v4}{arXiv:0906.5565v4}}
}

@article{LTintegrability,
  author = {Lucietti, James and Tomlinson, Fred},
  title = {Moduli space of stationary vacuum black holes from integrability},
  journal = {Advances in Theoretical and Mathematical Physics},
  volume = {26},
  year = {2022},
  note = {\href{https://arxiv.org/abs/2008.12761v2}{arXiv:2008.12761v2}}
}

@article{LTlens,
  author = {Lucietti, James and Tomlinson, Fred},
  title = {On the nonexistence of a vacuum black lens},
  journal = {Journal of High Energy Physics},
  volume = {2021},
  number = {2},
  pages = {005},
  year = {2021},
  note = {\href{https://arxiv.org/abs/2012.00381v2}{arXiv:2012.00381v2}}
}

@misc{IRSI,
  author = {{Institute for Recursive Self Improvement}},
  title = {A uniform algebraic obstruction for the simplest vacuum black lens},
  year = {2026},
  note = {\href{https://irsi.ai/notes/physics-black-lens/}{Research note}, version dated 29 October 2026}
}

@article{KWY,
  author = {Khuri, Marcus and Weinstein, Gilbert and Yamada, Sumio},
  title = {Stationary vacuum black holes in 5 dimensions},
  journal = {Differential Geometry and its Applications},
  volume = {57},
  pages = {23--64},
  year = {2018},
  note = {\href{https://arxiv.org/abs/1711.05229v2}{arXiv:1711.05229v2}}
}

@misc{Armas,
  author = {Armas, Jay},
  title = {A non-extremal black lens in minimal supergravity},
  year = {2026},
  note = {\href{https://arxiv.org/abs/2612.22142v1}{arXiv:2612.22142v1}}
}

@misc{Wen,
  author = {Wen, Jiaxu},
  title = {A determinant obstruction to five-dimensional vacuum black lenses},
  year = {2026},
  note = {\href{https://www.alphaxiv.org/abs/2612.determinant-obstruction-vacuum-black-lenses.pdf}{Full manuscript and supplement}, version 1, dated 31 December 2026}
}

@misc{Brofos,
  author = {Brofos, James},
  title = {Classification of stationary, biaxially symmetric vacuum black holes with a single nondegenerate horizon in five dimensions},
  year = {2026},
  note = {\href{https://github.com/JamesBrofos/5d-vacuum-black-holes/tree/4c665cd4dcad3f48fccb4186841bcd5d05996775}{Lean repository and notes}, commit \texttt{4c665cd4dcad}}
}

@article{Tangherlini,
  author = {Tangherlini, Frank R.},
  title = {Schwarzschild field in {$n$} dimensions and the dimensionality of space problem},
  journal = {Il Nuovo Cimento},
  volume = {27},
  pages = {636--651},
  year = {1963},
  note = {\href{https://doi.org/10.1007/BF02784569}{doi:10.1007/BF02784569}}
}

@article{MP,
  author = {Myers, Robert C. and Perry, Malcolm J.},
  title = {Black holes in higher dimensional space-times},
  journal = {Annals of Physics},
  volume = {172},
  pages = {304--347},
  year = {1986},
  note = {\href{https://doi.org/10.1016/0003-4916(86)90186-7}{doi:10.1016/0003-4916(86)90186-7}}
}
\end{document}